\documentclass[a4paper,10pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[textwidth=145mm,textheight=224mm]{geometry}
\usepackage{microtype,amsmath,amssymb,amsthm,stmaryrd}
\usepackage{xcolor,graphicx,booktabs,multirow,tikz}
\usetikzlibrary{arrows.meta,positioning,fit,calc,backgrounds}
\usepackage{hyperref}
\usepackage[nameinlink]{cleveref}
\newtheorem{theorem}{Theorem}
\makeatletter
\DeclareRobustCommand{\isaname}[1]{\texttt{\isa@split#1_\isa@end}}
\def\isa@split#1_#2\isa@end{#1\ifx\relax#2\relax\else\_\allowbreak\isa@split#2\isa@end\fi}
\makeatother
\newcommand{\oblig}[1]{\textsc{#1}}
\newcommand{\verdict}[1]{\textsf{\small #1}}
\newcommand{\ctor}[1]{\textsf{#1}}

\newcommand{\Traces}{\mathcal{T}}
\newcommand{\NodeColl}{\mathcal{C}}
\newcommand{\ActColl}{\mathcal{A}}
\newcommand{\Report}{\mathcal{R}}
\newcommand{\Verd}{\mathcal{V}}
\newcommand{\Glob}{\mathcal{G}}
\newcommand{\cover}{\mathit{cover}}
\newcommand{\adm}{\mathit{adm}}
\newcommand{\conc}{\gamma}
\newcommand{\sol}{\sigma}

\newcommand{\stat}[1]{\ifcsname stat:#1\endcsname\csname stat:#1\endcsname\else\errmessage{unknown stat #1}\fi}
\expandafter\def\csname stat:corpus.by_group.00-sanity\endcsname{11}
\expandafter\def\csname stat:corpus.by_group.01-random\endcsname{1}
\expandafter\def\csname stat:corpus.by_group.02-control-flow\endcsname{18}
\expandafter\def\csname stat:corpus.by_group.03-procedures\endcsname{19}
\expandafter\def\csname stat:corpus.by_group.04-globals\endcsname{12}
\expandafter\def\csname stat:corpus.by_group.05-checks\endcsname{4}
\expandafter\def\csname stat:corpus.by_group.06-reachability\endcsname{20}
\expandafter\def\csname stat:corpus.by_group.07-sign-precision\endcsname{25}
\expandafter\def\csname stat:corpus.by_group.08-tooling\endcsname{1}
\expandafter\def\csname stat:corpus.by_group.09-parser\endcsname{3}
\expandafter\def\csname stat:corpus.by_group.10-arithmetic\endcsname{16}
\expandafter\def\csname stat:corpus.by_group.11-graph-snapshot\endcsname{16}
\expandafter\def\csname stat:corpus.by_group.12-widening\endcsname{9}
\expandafter\def\csname stat:corpus.by_group.13-full-state-dot\endcsname{4}
\expandafter\def\csname stat:corpus.by_group.14-min-max\endcsname{4}
\expandafter\def\csname stat:corpus.by_group.15-solver-choice\endcsname{18}
\expandafter\def\csname stat:corpus.by_group.16-composite-domain\endcsname{23}
\expandafter\def\csname stat:corpus.by_group.17-call-string\endcsname{21}
\expandafter\def\csname stat:corpus.by_group.18-parity\endcsname{8}
\expandafter\def\csname stat:corpus.by_group.19-paper-examples\endcsname{7}
\expandafter\def\csname stat:corpus.by_group.20-nested-loops\endcsname{4}
\expandafter\def\csname stat:corpus.by_group.21-context-sensitivity\endcsname{13}
\expandafter\def\csname stat:corpus.by_group.22-congruence\endcsname{19}
\expandafter\def\csname stat:corpus.by_group.23-arithmetic-diagnostics\endcsname{15}
\expandafter\def\csname stat:corpus.by_group.24-site-figures\endcsname{71}
\expandafter\def\csname stat:corpus.by_group.25-cooperation\endcsname{15}
\expandafter\def\csname stat:corpus.by_group.28-flavors\endcsname{9}
\expandafter\def\csname stat:corpus.cases\endcsname{386}
\expandafter\def\csname stat:corpus.groups\endcsname{27}
\expandafter\def\csname stat:corpus.kinds.known-imprecision\endcsname{75}
\expandafter\def\csname stat:corpus.kinds.other\endcsname{37}
\expandafter\def\csname stat:corpus.kinds.precision\endcsname{261}
\expandafter\def\csname stat:corpus.kinds.soundness\endcsname{13}
\expandafter\def\csname stat:corpus.lines\endcsname{16{,}684}
\expandafter\def\csname stat:eval_witnesses\endcsname{164}
\expandafter\def\csname stat:generated_ocaml\endcsname{13{,}109}
\expandafter\def\csname stat:handwritten_ocaml\endcsname{4{,}922}
\expandafter\def\csname stat:isabelle.code\endcsname{39{,}481}
\expandafter\def\csname stat:isabelle.defs\endcsname{1{,}431}
\expandafter\def\csname stat:isabelle.directories.Abstract_Interpreter\endcsname{21{,}228}
\expandafter\def\csname stat:isabelle.directories.Analyses\endcsname{15{,}800}
\expandafter\def\csname stat:isabelle.directories.Examples\endcsname{7{,}231}
\expandafter\def\csname stat:isabelle.directories.Executable_Surface\endcsname{5{,}222}
\expandafter\def\csname stat:isabelle.directories.Program_Model\endcsname{9{,}996}
\expandafter\def\csname stat:isabelle.doc\endcsname{12{,}855}
\expandafter\def\csname stat:isabelle.kinds.declarations.abbreviation\endcsname{126}
\expandafter\def\csname stat:isabelle.kinds.declarations.class\endcsname{5}
\expandafter\def\csname stat:isabelle.kinds.declarations.datatype\endcsname{52}
\expandafter\def\csname stat:isabelle.kinds.declarations.definition\endcsname{904}
\expandafter\def\csname stat:isabelle.kinds.declarations.fun\endcsname{224}
\expandafter\def\csname stat:isabelle.kinds.declarations.inductive\endcsname{7}
\expandafter\def\csname stat:isabelle.kinds.declarations.inductive_set\endcsname{1}
\expandafter\def\csname stat:isabelle.kinds.declarations.locale\endcsname{47}
\expandafter\def\csname stat:isabelle.kinds.declarations.primrec\endcsname{6}
\expandafter\def\csname stat:isabelle.kinds.declarations.record\endcsname{22}
\expandafter\def\csname stat:isabelle.kinds.declarations.type_synonym\endcsname{37}
\expandafter\def\csname stat:isabelle.kinds.statements.corollary\endcsname{24}
\expandafter\def\csname stat:isabelle.kinds.statements.global_interpretation\endcsname{25}
\expandafter\def\csname stat:isabelle.kinds.statements.inductive_cases\endcsname{38}
\expandafter\def\csname stat:isabelle.kinds.statements.instantiation\endcsname{97}
\expandafter\def\csname stat:isabelle.kinds.statements.interpretation\endcsname{28}
\expandafter\def\csname stat:isabelle.kinds.statements.lemma\endcsname{2{,}516}
\expandafter\def\csname stat:isabelle.kinds.statements.lemmas\endcsname{44}
\expandafter\def\csname stat:isabelle.kinds.statements.sublocale\endcsname{11}
\expandafter\def\csname stat:isabelle.kinds.statements.theorem\endcsname{155}
\expandafter\def\csname stat:isabelle.lines\endcsname{59{,}477}
\expandafter\def\csname stat:isabelle.proofs\endcsname{2{,}695}
\expandafter\def\csname stat:isabelle.theories\endcsname{213}
\expandafter\def\csname stat:prof.browser_ratio_median\endcsname{3.32}
\expandafter\def\csname stat:prof.browser_ratio_runs\endcsname{485}
\expandafter\def\csname stat:prof.cases\endcsname{5{,}535}
\expandafter\def\csname stat:prof.cases_solved\endcsname{5{,}514}
\expandafter\def\csname stat:prof.configurations\endcsname{15}
\expandafter\def\csname stat:prof.depth_fits.congruence.contexts_at_max\endcsname{1{,}502}
\expandafter\def\csname stat:prof.depth_fits.congruence.evals\endcsname{0.99}
\expandafter\def\csname stat:prof.depth_fits.congruence.max_n\endcsname{1{,}500}
\expandafter\def\csname stat:prof.depth_fits.congruence.time\endcsname{2.11}
\expandafter\def\csname stat:prof.depth_fits.int.contexts_at_max\endcsname{2{,}002}
\expandafter\def\csname stat:prof.depth_fits.int.evals\endcsname{0.99}
\expandafter\def\csname stat:prof.depth_fits.int.max_n\endcsname{2{,}000}
\expandafter\def\csname stat:prof.depth_fits.int.time\endcsname{2.08}
\expandafter\def\csname stat:prof.depth_fits.interval.contexts_at_max\endcsname{2{,}002}
\expandafter\def\csname stat:prof.depth_fits.interval.evals\endcsname{0.99}
\expandafter\def\csname stat:prof.depth_fits.interval.max_n\endcsname{2{,}000}
\expandafter\def\csname stat:prof.depth_fits.interval.time\endcsname{2.10}
\expandafter\def\csname stat:prof.depth_fits.parity.contexts_at_max\endcsname{3}
\expandafter\def\csname stat:prof.depth_fits.parity.evals\endcsname{0.00}
\expandafter\def\csname stat:prof.depth_fits.parity.max_n\endcsname{2{,}000}
\expandafter\def\csname stat:prof.depth_fits.parity.time\endcsname{-0.01}
\expandafter\def\csname stat:prof.depth_fits.sign.contexts_at_max\endcsname{3}
\expandafter\def\csname stat:prof.depth_fits.sign.evals\endcsname{0.00}
\expandafter\def\csname stat:prof.depth_fits.sign.max_n\endcsname{2{,}000}
\expandafter\def\csname stat:prof.depth_fits.sign.time\endcsname{0.01}
\expandafter\def\csname stat:prof.fixtures\endcsname{369}
\expandafter\def\csname stat:prof.fixtures_ill_formed\endcsname{11}
\expandafter\def\csname stat:prof.fixtures_selected\endcsname{380}
\expandafter\def\csname stat:prof.flame.lookup_self_share\endcsname{0.61}
\expandafter\def\csname stat:prof.flame.membership_share\endcsname{0.37}
\expandafter\def\csname stat:prof.flame.report_share\endcsname{0.42}
\expandafter\def\csname stat:prof.flame.samples\endcsname{5{,}038}
\expandafter\def\csname stat:prof.flame.solver_share\endcsname{0.44}
\expandafter\def\csname stat:prof.meta.memory_gib\endcsname{24}
\expandafter\def\csname stat:prof.meta.reps\endcsname{3}
\expandafter\def\csname stat:prof.meta.timeout_s\endcsname{30}
\expandafter\def\csname stat:prof.scaling.by_family.call-sites-entry.evals\endcsname{0.87}
\expandafter\def\csname stat:prof.scaling.by_family.call-sites-entry.gap\endcsname{1.74}
\expandafter\def\csname stat:prof.scaling.by_family.call-sites-entry.time\endcsname{2.61}
\expandafter\def\csname stat:prof.scaling.by_family.call-sites-k1.evals\endcsname{0.98}
\expandafter\def\csname stat:prof.scaling.by_family.call-sites-k1.gap\endcsname{1.88}
\expandafter\def\csname stat:prof.scaling.by_family.call-sites-k1.time\endcsname{2.86}
\expandafter\def\csname stat:prof.scaling.by_family.globals.evals\endcsname{0.86}
\expandafter\def\csname stat:prof.scaling.by_family.globals.gap\endcsname{1.91}
\expandafter\def\csname stat:prof.scaling.by_family.globals.time\endcsname{2.76}
\expandafter\def\csname stat:prof.scaling.by_family.loops.evals\endcsname{0.99}
\expandafter\def\csname stat:prof.scaling.by_family.loops.gap\endcsname{1.82}
\expandafter\def\csname stat:prof.scaling.by_family.loops.time\endcsname{2.81}
\expandafter\def\csname stat:prof.scaling.by_family.points.evals\endcsname{0.96}
\expandafter\def\csname stat:prof.scaling.by_family.points.gap\endcsname{1.68}
\expandafter\def\csname stat:prof.scaling.by_family.points.time\endcsname{2.63}
\expandafter\def\csname stat:prof.scaling.by_family.procedures.evals\endcsname{0.99}
\expandafter\def\csname stat:prof.scaling.by_family.procedures.gap\endcsname{1.02}
\expandafter\def\csname stat:prof.scaling.by_family.procedures.time\endcsname{2.01}
\expandafter\def\csname stat:prof.scaling.by_family.recursion.evals\endcsname{0.98}
\expandafter\def\csname stat:prof.scaling.by_family.recursion.gap\endcsname{1.10}
\expandafter\def\csname stat:prof.scaling.by_family.recursion.time\endcsname{2.08}
\expandafter\def\csname stat:prof.scaling.by_family.variables.evals\endcsname{0.95}
\expandafter\def\csname stat:prof.scaling.by_family.variables.gap\endcsname{1.72}
\expandafter\def\csname stat:prof.scaling.by_family.variables.time\endcsname{2.67}
\expandafter\def\csname stat:prof.scaling.count\endcsname{8}
\expandafter\def\csname stat:prof.scaling.evals_max\endcsname{0.99}
\expandafter\def\csname stat:prof.scaling.evals_min\endcsname{0.86}
\expandafter\def\csname stat:prof.scaling.time_max\endcsname{2.86}
\expandafter\def\csname stat:prof.scaling.time_min\endcsname{2.01}
\expandafter\def\csname stat:prof.slowest_5pct_share\endcsname{0.89}
\expandafter\def\csname stat:prof.solve_median_ms\endcsname{0.23}
\expandafter\def\csname stat:prof.solve_p95_ms\endcsname{1.48}
\expandafter\def\csname stat:prof.timeouts\endcsname{21}
\expandafter\def\csname stat:semantics.lines\endcsname{998}
\expandafter\def\csname stat:semantics.pstep_rules\endcsname{14}
\expandafter\def\csname stat:semantics.theories\endcsname{6}
\expandafter\def\csname stat:solver.defs\endcsname{336}
\expandafter\def\csname stat:solver.lines\endcsname{30{,}560}
\expandafter\def\csname stat:solver.proofs\endcsname{554}
\expandafter\def\csname stat:solver.theories\endcsname{26}
\expandafter\def\csname stat:solver.used.code\endcsname{8{,}690}
\expandafter\def\csname stat:solver.used.defs\endcsname{92}
\expandafter\def\csname stat:solver.used.doc\endcsname{154}
\expandafter\def\csname stat:solver.used.lines\endcsname{9{,}533}
\expandafter\def\csname stat:solver.used.proofs\endcsname{168}
\expandafter\def\csname stat:solver.used.theories\endcsname{7}

\title{Voblint: End-to-End Soundness of a Context-Sensitive Goblint-Style Analyzer in Isabelle/HOL}
\author{Manuel Lerchner\\Technical University of Munich, Germany\\\texttt{manuel.lerchner@tum.de}}
\date{Preprint}
\hypersetup{pdftitle={Voblint: End-to-End Soundness of a Context-Sensitive Goblint-Style Analyzer in Isabelle/HOL},pdfauthor={Manuel Lerchner}}
\begin{document}
\maketitle
\begin{abstract}
Goblint-style analyzers solve side-effecting equations, where evaluating one
unknown can contribute to other unknowns. An existing Isabelle/HOL proof
establishes solver partial correctness without connecting the equations to
execution. We mechanize this connection for a scalar imperative language
with recursive procedures but no pointers or heap memory.

We adapt the local traces of Schwarz et al.\ to record procedure activations
and the callers resumed by returns. A context policy relates concrete calls
to one or more analysis contexts. A cover assigns sets of stores to program
points and contexts as candidate overapproximations of reachability.
We prove that five local obligations suffice for a cover to contain every
valid trace's final store in every admitted context, on any control-flow
graph. A post-solution assigns abstract values that bound each equation's
result and side effects. When the abstract operations are sound and the
routing agrees with the context policy, every post-solution induces a
cover. The verified solver computes a post-solution when it returns.

For every accepted configuration, whenever the Isabelle-defined analyzer
returns a report, it overapproximates the stores reached by finite
source executions from the prescribed initial states. Whenever execution
reaches a check, \verdict{PROVED} guarantees that its condition holds,
and \verdict{REFUTED} guarantees that it fails. Neither verdict
establishes reachability. This source-level guarantee applies to the Isabelle-defined analyzer; solver termination, parsing, and correctness of generated code
are not established.
\end{abstract}

\par\smallskip
\noindent\textbf{Related version:} Master's thesis~\cite{lerchner26thesis}.\par
\noindent\textbf{Software:} Isabelle/HOL formalization and analyzer~\cite{voblint}, \url{https://doi.org/10.5281/zenodo.23260696}.\par
\noindent\textcopyright\ Manuel Lerchner. Licensed under CC BY 4.0.

\section{Introduction}
\label{sec:intro}

A context-sensitive static analyzer can distinguish abstract states for
different calling contexts at the same program point. A context groups calls,
for example by their call sites or abstract argument values. In the program of \cref{fig:running},
\texttt{main} calls \texttt{bump(5)} and \texttt{bump(4)}, and \texttt{bump}
returns its argument plus one. An interval analysis without calling contexts must describe both calls at
the return of \texttt{bump} and therefore cannot prove either check. With contexts distinguishing the arguments, the analysis handles each call
separately and proves both checks. Goblint analyzes C~\cite{vojdani16,seidl26} using such contexts through a
\emph{side-effecting constraint system}~\cite{seidl03,apinis12}. Its inequations relate unknowns
indexed by program point and context, and the right-hand side of one unknown
may also contribute to other unknowns. A generic top-down solver starts from
a queried unknown and discovers dependencies as it evaluates right-hand sides.
A defect in any of these layers can produce an unsound verdict.
\Cref{sec:evaluation} examines one such defect in Goblint's remainder operation.

Stade et al.\ proved the solver partially correct in
Isabelle/HOL~\cite{stade24}, and Tilscher et al.\ extended the proof to side
effects~\cite{tilscher26}. A valuation assigns an abstract value to each unknown.
When the solver terminates, its valuation satisfies
the inequations for all solved unknowns. It is a \emph{post-solution} on that set. The solved set is closed under right-hand-side reads of local unknowns:
reading a local unknown requires it to be solved too. These properties form
the solver's certificate. To derive program correctness from it, we must prove that the
equations soundly approximate execution and that the report preserves their
guarantee. The semantic connection requires associating reachable stores
(assignments of integer values to variables) with calling contexts. Such semantics are established in the
literature~\cite{sharir81,knoop92,jeannet04,vanhorn10} (\cref{sec:related}). To
our knowledge, no mechanization connects a source semantics through such a context-indexed
semantics to a side-effecting constraint system and its verified solver.

We mechanize this connection in Voblint (verified Goblint), an Isabelle/HOL
formalization.
\begin{itemize}
  \item We adapt the local traces of Schwarz et al.~\cite{schwarz21} to
    procedure activations, each representing one invocation of a procedure. A context policy, which may admit several contexts
    for one call, relates these activation traces to contexts. A candidate overapproximation, or \emph{cover}, assigns sets of stores to
    nodes and contexts. We give five local obligations on covers for arbitrary
    control-flow graphs. We prove that any cover satisfying them contains the final store of every valid trace
    in every admitted context (\cref{sec:traces}).
  \item We prove that every post-solution of the generated, context-routed
    equations meets these obligations, assuming sound abstract operations and
    agreement between the context policy and the routing that selects callee contexts. The verified solver enters only through its
    certificate (\cref{sec:equations}).
  \item We prove an end-to-end theorem about the analyzer function that
    Isabelle exports to OCaml. For every accepted configuration, whenever the
    analyzer returns a report, the report covers every store reached by a finite source
    execution at its program point. Every definite verdict correctly classifies
    a check as true or false whenever execution reaches it (\cref{sec:theorem}).
  \item We exhibit concrete instances of the theorem, show that the faulty
    remainder operation behind a Goblint defect violates a domain obligation,
    and compare the verdicts obtained with different calling contexts on
    recursive programs (\cref{sec:evaluation}).
\end{itemize}
The solver, constraint systems, local traces, and separation of analyses and
solvers are inherited. Our context-indexed collecting semantics groups
reachable stores by node and context. The report guarantees cover both
individual contexts and their union at each node (\cref{sec:theorem}).

VIMP supports local and global integer variables and recursive procedures with
parameters and return values, but no pointers, arrays, or heap. The correctness
results are conditional on solver termination, which is not proved for every
program. The parser and report printer are unverified handwritten code;
Isabelle's code generator, the OCaml toolchain, and the solver-tracing hook
used in traced runs are trusted.

\section{Overview: One Call Through the Pipeline}
\label{sec:overview}

\begin{figure}[t]
\centering
\begin{minipage}[c]{0.27\textwidth}
\scriptsize
\begin{verbatim}
fun bump(n) {
  return n + 1;
}

fun main() {
  a = bump(5);
  b = bump(4);
  __voblint_check(a == 6);
  __voblint_check(b == 5);
}
\end{verbatim}
\end{minipage}%
\hfill
\begin{minipage}[c]{0.71\textwidth}
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[
  font=\scriptsize,
  pp/.style={draw, rounded corners=1pt, inner sep=2pt, minimum height=3.4ex, minimum width=27mm, align=left},
  bd/.style={pp, fill=black!6, minimum width=24mm},
  flow/.style={-{Stealth[length=1.5mm]}},
  call/.style={-{Stealth[length=1.6mm]}, thick, violet},
  ret/.style={-{Stealth[length=1.6mm]}, dashed, blue!70!black},
  lab/.style={font=\tiny, fill=white, inner sep=1pt}]
  \node[bd] (em) at (0, 0) {entry\_main};
  \node[pp] (p2) at (0, -0.9) {pp2\quad $a, b \in \top$};
  \node[pp] (p3) at (0, -2.3) {pp3\quad $a \in [6,6]$};
  \node[pp] (p4) at (0, -3.7) {pp4\quad \texttt{a == 6}: \verdict{PROVED}};
  \node[pp] (p5) at (0, -4.6) {pp5\quad \texttt{b == 5}: \verdict{PROVED}};
  \draw[flow] (em) -- (p2);
  \draw[flow, gray, dashed] (p2) -- node[lab, left=1mm] {continuation} (p3);
  \draw[flow, gray, dashed] (p3) -- node[lab, left=1mm] {continuation} (p4);
  \draw[flow] (p4) -- (p5);
  \begin{scope}[on background layer]
    \node[draw=gray!60, rounded corners, fit=(em)(p5), inner sep=4pt,
      label={[gray, font=\tiny]above:{\texttt{main}, context $c_0$}}] {};
  \end{scope}
  \node[bd] (b1e) at (5.2, -0.6) {entry\_bump\quad $n \in [5,5]$};
  \node[bd] (b1x) at (5.2, -1.7) {exit\_bump\quad $n \in [5,5]$};
  \draw[flow] (b1e) -- node[lab, right=1mm] {\texttt{return n + 1}} (b1x);
  \begin{scope}[on background layer]
    \node[draw=gray!60, rounded corners, fit=(b1e)(b1x), inner sep=4pt,
      label={[gray, font=\tiny]above:{\texttt{bump}, context $c_1 = [5,5]$}}] {};
  \end{scope}
  \node[bd] (b2e) at (5.2, -3.0) {entry\_bump\quad $n \in [4,4]$};
  \node[bd] (b2x) at (5.2, -4.1) {exit\_bump\quad $n \in [4,4]$};
  \draw[flow] (b2e) -- node[lab, right=1mm] {\texttt{return n + 1}} (b2x);
  \begin{scope}[on background layer]
    \node[draw=gray!60, rounded corners, fit=(b2e)(b2x), inner sep=4pt,
      label={[gray, font=\tiny]above:{\texttt{bump}, context $c_2 = [4,4]$}}] {};
  \end{scope}
  \draw[call] (p2.east) -- node[lab, above, pos=0.45] {enter} (b1e.west);
  \draw[ret] (b1x.west) -- node[lab, below, pos=0.55] {combine} (p3.east);
  \draw[call] (p3.east) -- node[lab, above, pos=0.45] {enter} (b2e.west);
  \draw[ret] (b2x.west) -- node[lab, below, pos=0.55] {combine} (p4.east);
\end{tikzpicture}} 
\end{minipage}
\caption{The running example. Left: the VIMP program. Right: its graph as the
analyzer solves it with intervals and entry-state contexts. Each frame is one
procedure in one context; \texttt{bump} gets one copy per entry state. Solid
violet arrows enter callees; dashed blue arrows combine caller and callee
states on return, and
dashed gray arrows link a call site to its continuation. Both checks are
\verdict{PROVED}. Without contexts, the single copy of \texttt{bump} joins both
calls and both checks are \verdict{UNKNOWN}: the analysis cannot establish
whether their conditions hold or fail. The states shown are analyzer
output using warrowing, an update rule combining widening and narrowing
for global unknowns (\cref{sec:equations}). Here $\top$ allows any integer.
The drawing omits the intermediate node of
\texttt{bump}'s body and the unreachable node after \texttt{return}.}
\label{fig:running}
\end{figure}

We follow the program of \cref{fig:running} through the analyzer, with
intervals and entry-state contexts: calls are grouped by the abstract values
of the callee's parameters at entry. The source program is compiled to a
procedure-aware control-flow graph (CFG). Each procedure $p$ has an entry node
$\ctor{FunctionEntry}\;p$ and a result node $\ctor{FunctionResult}\;p$. The
graph $g$ has two kinds of edges. An \emph{intraprocedural} edge
$(u, a, v) \in \mathit{intra}\;g$ carries an action $a$, such as an
assignment or a guard. A \emph{call} edge
$(u, e, \ctor{FunctionEntry}\;p, k) \in \mathit{calls}\;g$ leads from the call
site $u$ into $p$ and names the continuation $k$ at which the caller resumes.
Here $e$ describes the call, including its arguments and result destination.
A predicate $\Glob$ tells which variables are global. A proved forward
simulation relates every source execution to a graph execution with the same
store (\cref{sec:theorem}).

From the graph, the analyzer generates inequations over \emph{local unknowns}
$(v, c)$ for a node $v$ and a context $c$, and over \emph{global unknowns}
without a program point. These global unknowns hold shared analysis
information, including callee entry states; they are distinct from program
global variables. At \texttt{a = bump(5)}, the analysis's \emph{enter}
operation binds \texttt{n} to $[5,5]$, and this entry state is \emph{routed}
to the callee context $c_1 = [5,5]$; the second call routes to
$c_2 = [4,4]$. \Cref{sec:equations} gives the equations of a call. For these
two calls, the analyzer maintains separate context states and proves both
checks.

To interpret the abstract state in $c_1$, we need the concrete stores
associated with that context. Activation traces and a context policy define
this association (\cref{sec:traces}). The trace of the activation
\texttt{bump(5)} records its caller, the policy admits $c_1$ for that call, and
the \emph{activation collecting
semantics} $\ActColl(v, c)$ collects the final stores of the traces that end
at $v$ and carry $c$. The \emph{node collecting semantics} $\NodeColl(v)$
collects them regardless of context. An analyzer report $\mathit{res}$ defines
two sets at each node $v$. Its report set $\Report_{\mathit{res}}(v)$ is the
union of the stores represented by its abstract states at $v$ across all
contexts. The verdict set $\Verd_{\mathit{res}}(v)$ contains the stores in which
every definite verdict at $v$ holds: the check condition is true for
\verdict{PROVED} and false for \verdict{REFUTED}. Neither verdict asserts
reachability (\cref{sec:theorem}). The soundness argument is a chain of
inclusions at every node:
\begin{equation}
\label{eq:chain}
\text{reached stores}
\;\subseteq\; \NodeColl(v)
\;=\; \textstyle\bigcup_c \ActColl(v, c)
\;\subseteq\; \Report_{\mathit{res}}(v)
\;\subseteq\; \Verd_{\mathit{res}}(v).
\end{equation}
Each inclusion may add unreached stores, which costs precision, but none may
lose a reached store. \Cref{sec:theorem} proves the outer inclusions.

\section{Activation Traces and the Coverage Contract}
\label{sec:traces}

An abstract state at node $v$ in context $c$ needs a concrete interpretation.
We adapt local traces~\cite{schwarz21} to retain activations and callers, then
relate them to contexts, including call histories~\cite{sharir81}. The
coverage contract is independent of abstract domains, equations, and solvers.

A graph execution with a
plain frame stack does not record contexts. A frame holds only what is
needed to resume the caller and disappears at the return. Frames could carry a
ghost context, an annotation used only in the proof
(\cref{sec:mechanization}). We keep contexts out of the base trace semantics
and relate them to traces separately. Each call starts a new activation linked
to its caller; a return combines the completed callee trace with the caller
trace and resumes the caller.

\subsection{Activation traces}

An \emph{activation path} is the list of node--store pairs visited by one
activation. The constructors of an activation trace describe how an activation begins
or continues (\isaname{activation_trace}). $\ctor{Root}~\pi$ records
the activation of \texttt{main}. $\ctor{Call}~t'~\pi$ records a callee
activation and retains the caller trace $t'$ at the call site.
$\ctor{Resume}~t'~t''~\pi$ records the caller's continuation after the callee
trace $t''$ has completed. The observers $\mathit{path\_of}\;t$,
$\mathit{sink\_node}\;t$, and $\mathit{sink\_store}\;t$ return the path, its last
node, and its last store, respectively. The observer $\mathit{caller\_of}\;t$
returns the creating caller trace wrapped in $\mathit{Some}$, or
$\mathit{None}$ for the main activation. The operation
$\mathit{extend}\;t\;(v, s)$ appends a step to the path.

The datatype admits terms that no execution produces. Let $\mathit{entry}_g$ be the entry node of \texttt{main}. The set
$\Traces_{\Glob,g,S}$ of \emph{valid} traces of graph $g$ from initial stores
$S$ is defined by four rules mirroring graph execution
(\isaname{valid_activation_trace}). We omit the fixed subscripts below;
$@$ concatenates lists and $\#$ prepends an element. A rule derives the
conclusion below its line from the premises above it:
\begin{gather*}
\frac{s \in S}{\ctor{Root}\,[(\mathit{entry}_g, s)] \in \Traces}
\\[1ex]
\frac{t \in \Traces \quad (\mathit{sink\_node}\;t, a, v) \in \mathit{intra}\;g \quad s' \in \mathit{step}_a(\mathit{sink\_store}\;t)}{\mathit{extend}\;t\;(v, s') \in \Traces}
\\[1ex]
\frac{t \in \Traces \quad (\mathit{sink\_node}\;t, e, \ctor{FunctionEntry}\;p, k) \in \mathit{calls}\;g}{\ctor{Call}\;t\;[(\ctor{FunctionEntry}\;p,\; \mathit{enter}_e(\mathit{sink\_store}\;t))] \in \Traces}
\\[1ex]
\frac{\begin{array}{c}t'' \in \Traces \quad \mathit{caller\_of}\;t'' = \mathit{Some}\;t' \quad \mathit{sink\_node}\;t'' = \ctor{FunctionResult}\;p\\ (\mathit{sink\_node}\;t', e, \ctor{FunctionEntry}\;p, k) \in \mathit{calls}\;g\end{array}}{\ctor{Resume}\;t'\;t''\;\bigl(\mathit{path\_of}\;t' \mathbin{@} [(k, \mathit{combine}_e(\mathit{sink\_store}\;t', \mathit{sink\_store}\;t''))]\bigr) \in \Traces}
\end{gather*}
Here $\mathit{step}_a$ is the concrete meaning of an action, $\mathit{enter}_e$
binds the callee's formals to the call's arguments and resets its locals, and
$\mathit{combine}_e$ keeps the caller's locals, takes the callee's globals, and
assigns the return value to the call's destination (\isaname{combine_collect}).
A return resumes the activation identified by $\mathit{caller\_of}$.
The traces are defined for arbitrary graphs, so the return rule takes \emph{some} call edge from the caller's call site into $p$. It does
not require the edge through which the callee was entered. On compiled graphs
every call site has exactly one call edge (\isaname{calls_source_unique}), so
the two coincide.

Every finite source execution of a well-formed program yields a valid trace
that ends at the corresponding node with the same store, and whose chain of
callers represents the runtime frame stack
(\isaname{source_run_has_activation_trace}). The final stores of valid traces,
collected per node, form the node collecting semantics
$\NodeColl_{\Glob,g,S}(v)$ (\isaname{node_collect}).

The constructors follow patterns from the local traces of Schwarz et
al.~\cite{schwarz21}: initial traces, thread creation, and binary lock
acquisition incorporating a second trace. Voblint adapts these patterns to
procedure entry and return (\cref{sec:related}).

\subsection{Calling contexts as a relation}

Call-string contexts record the last $k$ call sites; entry-state contexts
record the abstract values of the formals at entry. A \emph{context policy}
specifies which callee contexts a concrete call may belong to. It maps a call
site $u$, a caller context $c$, a description of the call, the caller's store,
and the entered store to the
\emph{set} of admitted callee contexts (\isaname{context_policy}). The result
is a set because Goblint's enter may return several
alternatives for one call, each routed separately. The set may be empty, for instance at a
call the analysis considers unreachable. The supplied analyses return a single
entry alternative, so a call is admitted in at most one context per caller
context. A Sign-analysis instance demonstrates the relational case: its enter
returns two overlapping alternatives, the plain entry state and one that
forgets the formals. One concrete call is then admitted in two contexts
(\isaname{ov_two_contexts_admitted}).

For a call edge $e$ into $p$, we write $\adm_{u,c}(e, s, s')$ for the set the
policy returns for the call described by $e$ and $p$, caller store $s$ and
entered store $s'$. We write $c' \in \adm^{\exists}_{u,c}(p, s, s')$ when some call edge from $u$
into $p$ maps $s$ to the entered store $s'$ and the policy admits $c'$ for it
(\isaname{admits_call_context}). For a fixed initial context $c_0$, the contexts a trace carries are defined
inductively (\isaname{activation_context_rel}):
\begin{gather*}
\frac{}{\ctor{Root}\;\pi \text{ carries } c_0}
\qquad
\frac{t' \text{ carries } c}{\ctor{Resume}\;t'\;t''\;\pi \text{ carries } c}
\\[1ex]
\frac{t \text{ carries } c \quad c' \in \adm^{\exists}_{\mathit{sink\_node}\,t,\,c}(p, \mathit{sink\_store}\;t, s')}{\ctor{Call}\;t\;((\ctor{FunctionEntry}\;p, s') \mathbin{\#} \pi) \text{ carries } c'}
\end{gather*}
That is, the root carries the initial context $c_0$, a callee carries every
context admitted for its call from some context of its caller, and a resumed activation keeps the contexts it had
before the call. Traces store no context, so the policy is a parameter of
every theorem below. The activation collecting semantics collects the final
stores of the valid traces that end at $v$ and carry $c$
(\isaname{activation_collect}):
\[
\ActColl_{\Glob,\adm,c_0,g,S}(v, c) \;=\; \{\, \mathit{sink\_store}\;t \mid t \in \Traces_{\Glob,g,S},\; \mathit{sink\_node}\;t = v,\; t \text{ carries } c \,\}.
\]
In the running example, the final store of \texttt{bump(5)} lies in
$\ActColl(\ctor{FunctionResult}\;\texttt{bump}, [5,5])$ and that of
\texttt{bump(4)} in $\ActColl(\ctor{FunctionResult}\;\texttt{bump}, [4,4])$,
whereas $\NodeColl$ at that node contains both.

\subsection{The coverage contract}

A \emph{cover} assigns a set of stores to each node and context. The four
rules for valid traces give rise to four preservation obligations on a cover.
A fifth obligation ensures that each call from a covered store is admitted in
at least one context. We express this contract in the locale
\isaname{activation_coverage}; an Isabelle locale packages named parameters and
assumptions~\cite{ballarin14}. Write $\cover(v,c)$ for the assigned set. The obligations are as follows, with the call obligations
quantified over every call edge $(u, e, \ctor{FunctionEntry}\;p, k)$:
\begin{align*}
  &\oblig{Init} && s \in S \implies s \in \cover(\mathit{entry}_g, c_0)\\
  &\oblig{Intra} && (u, a, v) \in \mathit{intra}\;g,\; s \in \cover(u, c),\; s' \in \mathit{step}_a(s) \implies s' \in \cover(v, c)\\
  &\oblig{Call} && s \in \cover(u, c),\; c' \in \adm_{u,c}(e, s, \mathit{enter}_e(s))\\
  &&&\quad \implies \mathit{enter}_e(s) \in \cover(\ctor{FunctionEntry}\;p, c')\\
  &\oblig{Return} && s \in \cover(u, c),\; c' \in \adm^{\exists}_{u,c}(p', s, s'),\\
  &&&\quad t \in \cover(\ctor{FunctionResult}\;p, c') \implies \mathit{combine}_e(s, t) \in \cover(k, c)\\
  &\oblig{Total} && s \in \cover(u, c) \implies \adm_{u,c}(e, s, \mathit{enter}_e(s)) \neq \emptyset
\end{align*}
\oblig{Return} ranges over every procedure $p'$ and entered store $s'$
admitted at the call site. As in the return rule, the call edge $e$ used to
resume the caller can differ from the edge used to enter the callee. On a
graph with one call edge per call site, $p' = p$ and both operations use the
same edge.

If no context admits a call from a covered store, \oblig{Call} and
\oblig{Return} hold vacuously. They therefore do not ensure that the cover at
the continuation includes the returned store, even though the resumed caller
still carries its contexts there. Without \oblig{Total}, a cover that meets the
other four obligations can miss a reached store
(\isaname{total_dropped_unsound}). \oblig{Total} asks only about covered
stores, because an entry-state policy admits no context for stores the
analysis has excluded. Call strings and the unit policy, which admits one
context for every activation, meet it for every cover
(\isaname{call_context_total_on_of_fun}).

\begin{theorem}[Context-indexed soundness, \isaname{activation_collect_sound}]
\label{thm:contract}
If a cover meets the five obligations of \isaname{activation_coverage}, then
$\ActColl(v, c) \subseteq \cover(v, c)$ for every node $v$ and context $c$.
\end{theorem}

\subparagraph*{Proof idea.}
The proof inducts over valid traces. The invariant states that a trace
carries some context and its final store is covered in every context it carries. A single-trace invariant does not suffice for the return rule, which
needs the invariant for the caller recovered through $\mathit{caller\_of}$.
The induction therefore carries the invariant along the whole chain of
callers (\isaname{caller_chain_covered}, an instance of the induction
principle \isaname{caller_chain_closure}).

\oblig{Total} is used twice. In the call case, it supplies a context for the
new callee. In the return case, it supplies an admitted callee context $c'$
for each context $c$ of the resumed caller, using the callee's own entry edge.
The callee then carries $c'$ (\isaname{activation_context_rel_caller_entryI}),
so its exit store is covered at $c'$. \oblig{Return} ensures that combining
the caller store and callee exit store yields a store in the cover at the
continuation in context $c$. This is why \oblig{Return} ranges over the admitted
entry ($p'$, $s'$), which can differ from the entry specified by the call edge used for resumption.

Under the contract, every valid trace therefore carries at least one context,
so taking the union over contexts recovers the node collecting semantics
(\isaname{node_collect_eq_Union_activation_collect}):
\[
\NodeColl(v) \;=\; \textstyle\bigcup_c \ActColl(v, c).
\]

\section{From Equations to a Cover}
\label{sec:equations}

The equations follow Goblint's \texttt{Spec} interface~\cite{vojdani16,seidl26}
and side-effecting constraint systems~\cite{seidl03,apinis12}. We show how
sound abstract operations, context routing, and the solver
certificate~\cite{tilscher26} establish the five coverage obligations.

\subsection{The analysis interface}

An analysis describes the stores at a node by an abstract state $d$. The
concretization $\conc(d, \rho)$ is the set of stores it represents,
parameterized by $\rho$, the solved values of the analysis's global unknowns.
We suppress $\rho$ when it plays no role. The
analysis supplies the record \isaname{dg_spec}, the counterpart of Goblint's
\texttt{Spec}: one transfer per kind of edge action, an enter operation, and
two combine operations. A transfer computes an abstract successor state. A call transfer retains the caller's state alongside
the callee's entry state. After the return, the
caller's locals come from before the call, while the globals and the result
come from the callee. Enter therefore returns a list of entry pairs $(q, d)$:
a resume state $q$ describing the caller's store and an entry state $d$
describing the store in which the callee starts. After the return,
\emph{combine\_env} merges the callee's exit state into $q$, taking the
callee's globals, and \emph{combine\_assign} then writes the return value to
the call's destination. Together they mirror the concrete
$\mathit{combine}_e$ of \cref{sec:traces}. A transfer may also publish
contributions, meaning abstract values that must be included in
the analysis's global unknowns. We interpret its output using the join of the
previous global values and these contributions.

The local soundness laws of transfers and combine form the locale
\isaname{analysis_contract}: the concretization is monotone, each transfer
covers every concrete successor store, and combine covers $\mathit{combine}_e(s, t)$
whenever $q$ covers $s$ and the exit state covers $t$. The routing conditions
below require enter to return a pair
covering the caller's store and the entered store
(\isaname{entry_pairs_cover}). Each context policy must satisfy these
conditions, which are separate from \isaname{analysis_contract}. A numeric
domain proves only its abstract operations sound. The framework derives the
transfers once for all domains, following Nipkow and Klein's generic
interpreter~\cite[Sect.~13.5]{nipkow14}. The implemented domains are Sign,
Interval, Parity, Congruence, and Int, a reduced product that combines all four
and propagates information between them.

\subsection{Context-indexed equations and routing}

Write $\sol(v,c)$ for the value assigned to local unknown $(v,c)$ by the
solved valuation. The unknown's right-hand side joins four sources (\isaname{routed_node_rhs_parts}):
\begin{itemize}
  \item the initial state at the program entry;
  \item the transfer along each intraprocedural edge into $v$, in the same
    context $c$;
  \item the combined result of each call returning to $v$;
  \item at a procedure entry, the entry states published to it.
\end{itemize}
At a call, a \emph{routing function} $\mathit{route}$ chooses the callee
context from the call site, the caller context, the entry state and the call.
Consider a call edge $(u, e, \ctor{FunctionEntry}\;p, k)$ in caller context
$c$. For each entry pair $(q, d)$ returned by enter for $\sol(u, c)$, the
continuation's right-hand side includes a contribution
(\isaname{routed_call_alternative_program}). If $d$ is bottom
($\bot$, representing no stores), the
contribution is $\mathit{combine}(q, \bot)$. Otherwise, let
$c' = \mathit{route}(u, c, d, e)$; the contribution is the program
\[
\text{publish } d \text{ to } \mathit{seed}(p, c');\quad
r \leftarrow \text{read } (\ctor{FunctionResult}\;p, c');\quad
\mathit{combine}(q, r).
\]
This program is a sequence of solver operations, not source-language code.
Here $\mathit{seed}(p,c')$ is a global unknown accumulating entry states for
$p$ in $c'$. The entry equation of $(\ctor{FunctionEntry}\;p, c')$ reads it.
In the running example, the call \texttt{bump(5)} in
$c_0$ publishes $n \in [5,5]$ to $\mathit{seed}(\texttt{bump}, [5,5])$, reads
the result of \texttt{bump} in $[5,5]$, and combines it with the resume state
of \texttt{main}. The same equation construction handles recursive calls,
which can introduce cyclic dependencies.

The locale \isaname{routed_context} connects abstract routing to the concrete
policy $\adm$ through adequacy and totality.
\begin{description}
  \item[Adequacy] (\isaname{routing_adequate}). If $\adm$ admits $c'$ for a call
    from a store that the caller's solved state describes, then enter produces
    a pair $(q, d)$ routed to $c'$. The pair's resume state covers the
    caller's store, and its entry state covers the entered store. The
    callee's entry unknown in $c'$ is solved.
  \item[Totality] (\isaname{routing_total}). $\adm$ admits at least one context
    for every call from a store that the caller's solved state describes.
\end{description}
For the unit policy and for call strings, $\adm$ admits exactly the context the
routing function computes from the call site and the caller context. Totality
is then immediate, and adequacy reduces to entry coverage and the routed entry
unknown being solved.

For entry-state contexts, the policy \isaname{routed_entry_context_rel} is
defined from the solved valuation $\sol$:
\[
\adm_{u,c}(e, s, s') \;=\; \{\, \mathit{route}(u, c, d, e) \mid
(q, d) \in \mathit{enter}_e(\sol(u, c)),\; s \in \conc(q),\; s' \in \conc(d) \,\}.
\]
In words, a context is admitted when an entry pair of the solved caller state
covers both concrete stores and is routed there. We first fix $\sol$ and
then define the policy. This policy determines which contexts contain each
store, while their union $\NodeColl$ remains unchanged. \Cref{sec:related} compares this with a posteriori
soundness~\cite{might09}. For entry-state contexts, $\ActColl(v, c)$
therefore depends on the analysis that produced $\sol$.

\begin{table}[t]
\centering
\footnotesize
\begin{tabular}{@{}lp{0.58\textwidth}@{}}
\toprule
Hypothesis & Reading \\
\midrule
\texttt{analysis\_contract} & transfers and combine are sound \\
\texttt{pp} (\texttt{post\_bounded}) & the query is in $W$, and at each unknown of $W$, $\sol$ bounds the right-hand side and every side effect it publishes \\
\texttt{sg\_cov}, \texttt{sg\_uncov} & the cover is $\conc(\sol(v,c), \rho)$ on $W$ and $\emptyset$ elsewhere \\
\texttt{fwd} & an intraprocedural edge from an unknown of $W$ with a non-empty state leads into $W$ \\
\texttt{comb\_fwd} & a call's continuation is in $W$ in the caller's context \\
\texttt{routing\_adequate}, & the policy agrees with the routing \\
\quad\texttt{routing\_total} & \\
\texttt{resolve\_sound} & callee resolution lists every procedure a covered store can call \\
\texttt{calls\_unique} & each call site has one call edge (\isaname{calls_source_unique}) \\
\texttt{is\_bot\_sound}, \texttt{is\_bot\_bot} & a state classified as bottom describes no store, and $\bot$ is classified as bottom \\
\texttt{cmb\_wf}, \texttt{extra\_wf} & the generated call and seed contributions are well-formed programs over unknowns \\
\texttt{finC}, \texttt{finE} & the graph has finitely many edges \\
seed keys & seed unknowns differ from all other global unknowns \\
\bottomrule
\end{tabular}
\caption{Hypotheses of \cref{thm:routed}, stated over a set $W$ of local
unknowns: all assumptions of the locales \isaname{routed_context} and
\isaname{dg_context_activation}. The theorem adds three premises: the program
entry is in $W$ in context $c_0$, the initial state describes the initial
stores under initial global values $\rho_0$, and $\rho_0 \leq \rho$.}
\label{tab:hypotheses}
\end{table}

\begin{theorem}[Routed collecting soundness, \isaname{activation_collect_dg_sound}]
\label{thm:routed}
Under the hypotheses of \cref{tab:hypotheses}, if $(\mathit{entry}_g, c_0) \in W$,
the initial state describes the initial stores under initial global values
$\rho_0$, and $\rho_0 \leq \rho$, then $\ActColl(v, c) \subseteq \cover(v, c)$
for all $v$ and $c$, where $\cover(v, c) = \conc(\sol(v, c), \rho)$ on $W$
and $\emptyset$ elsewhere.
\end{theorem}

The proof checks the five obligations of \cref{thm:contract} for this cover.
The initial state and $\rho_0 \leq \rho$ give \oblig{Init}. The edge
transfers and \texttt{fwd} give \oblig{Intra}. \oblig{Call} follows from adequacy and entry coverage.
\oblig{Return} follows from adequacy and combine soundness.
\oblig{Total} follows from totality. Both bounds of \texttt{pp} are needed because a
value reaches its target unknown as an answer or as a published side effect,
such as an entry state published to a seed.
Here \texttt{calls\_unique} identifies the admitted and returning call edges.

\subsection{The solver certificate}

\Cref{thm:routed} requires closure under execution steps. The verified
top-down solver~\cite{tilscher26} instead provides \isaname{part_post_solution}
for its query $x$, solved set $V$, and result $\sol$. This certificate states
that $x \in V$ and $V$ is closed under right-hand-side reads of local unknowns.
The result $\sol$ bounds the right-hand side and every side effect of each
solved unknown.

The solver works backward from its query, the result of
\texttt{main}, while \cref{thm:routed} follows executions forward from the
entry. The bridge takes $W$ to be the \emph{live} part of $V$: the unknowns $(u, c)$
such that $u$ belongs to a procedure $q$ whose result
$(\ctor{FunctionResult}\;q, c)$ is in $V$ (\isaname{live_unknowns}). The
compiler ends every body with a return edge, so every node of a procedure
reaches the procedure's result through intraprocedural edges and
call-to-continuation steps. The result's right-hand side reads its
predecessors, so closure under reads puts all nodes of a procedure into $V$
once its result is in $V$ in that context.

The same closure argument applies to callees. For a non-bottom routed entry state, $(k,c) \in V$ reads
$(\ctor{FunctionResult}\;p,c')$ (\isaname{sol_vars_callee_result}). The callee's nodes are therefore live in
$c'$, including its entry. If the entry state is bottom, no concrete store enters
the callee, so this case requires no callee coverage.
\isaname{live_unknowns_cover} proves, from a well-formed
program and a completed solver run, that the live set contains the program entry
and satisfies the closure hypotheses of \cref{tab:hypotheses}.

Structural reachability also holds for an activation that never returns, because the argument follows the equations, not executions.
\Cref{thm:routed} applies to the live subset $W$ of the solved unknowns $V$.
The report publishes the states associated with all unknowns in $V$, so it
can include more states than the proof requires. This preserves soundness
because the report only has to contain the cover.

The rest of the proof never inspects the solver. The analysis locale takes it
as a parameter with four assumptions (\isaname{certified_solver}). A run
satisfying its domain predicate, which identifies terminating inputs, yields
\isaname{part_post_solution} and a finite solved set. A returned executable
run lies in that domain and agrees with the logical solver. These facts are proved for the vendored solver under each of its five
update rules for global unknowns (\isaname{td_certified_solver}). An update
rule decides how contributions to a global unknown accumulate: by join, by
join per contributing right-hand side, or by \emph{warrowing}, which combines
widening and narrowing~\cite{tilscher26}. Any solver satisfying this
certificate can reuse the same semantic
soundness proof.

\section{The End-to-End Theorem}
\label{sec:theorem}

The solved valuation bounds the context-indexed collecting semantics of the
CFG\@. A forward simulation connects source and graph executions, following
the CompCert methodology~\cite{leroy09}. Report construction then preserves
coverage and gives sound verdicts.

\subparagraph*{From source to graph.}
VIMP has a small-step semantics \isaname{pstep} over configurations
$(r, s, \mathit{frs})$ of a residual command (the code left to execute), a
store, and a frame stack. A
call pushes a frame holding the caller's store and destination and continues
with the callee's body followed by a $\mathit{Restore}$ marker; the marker pops
the frame and combines the stores as in \cref{sec:traces}
(\isaname{pstep}, rules \texttt{Call} and \texttt{RestoreStep}). A call whose
arity does not match, or whose callee is undeclared, is stuck; well-formedness
excludes such programs.

The compiler uses continuations to translate each procedure body into a
procedure-aware CFG\@. A forward simulation matches each source step with graph
steps that reach the same store (\isaname{csim_star}).

A source configuration does not determine a graph node. The residual command can occur in both branches of
\texttt{if (b) \{x = 1;\} else \{x = 1;\}}. The proof therefore annotates every
command of the program with its nodes. The relation
$p, s_0 \vdash (r, s, \mathit{frs}) \rhd v$ (\isaname{at_node}) holds when some
run of the annotated program from $s_0$ reaches an annotated configuration
that erases to $(r, s, \mathit{frs})$, names $v$, and is related to $v$ by the
simulation. In the example, the configuration after either branch is
observed at both branch nodes. The theorem quantifies over every node at which
a configuration is observed.

Combining the simulation with the result of \cref{sec:traces} shows that every
store reached by a finite source execution lies in $\NodeColl$ at a node
related to that execution (\isaname{source_reaches_node_collect}). For the
annotated program, this holds at every node where the execution is observed
(\isaname{csim_point_compile_prog}).

\subparagraph*{From valuation to report.}
The analyzer function \isaname{run_voblint} takes a configuration and a
program. The configuration selects the analyses, the update rule for global
unknowns, the context policy and call-string length, and the placement of
program globals. The function rejects an invalid
configuration or an ill-formed program, and otherwise runs the executable
solver and returns $\ctor{Analysed}~\mathit{res}$ when the solver returns a
result (\isaname{run_voblint}). At each node, the report lists the states
computed for its solved contexts and classifies each check as
\verdict{PROVED}, \verdict{REFUTED}, \verdict{UNKNOWN} (undetermined), or
\verdict{DEAD} (unreachable). The sets $\Report_{\mathit{res}}(v)$ and
$\Verd_{\mathit{res}}(v)$ interpret these states and verdicts as in
\cref{sec:overview}.

In the Isabelle statement below, \texttt{fixes} declares typed parameters,
\texttt{defines} introduces abbreviations, \texttt{assumes} lists premises,
and \texttt{shows} gives the conclusion. Here $\Pi$ is the procedure table of $p$, and
$\Glob, \Pi \vdash (c, s, \mathit{frs}) \rightarrow_p^* (c', s', \mathit{frs}')$
is a finite execution of \isaname{pstep} from residual command $c$, store $s$
and frame stack $\mathit{frs}$. $\NodeColl_{\Glob,g,S}\,v$ is the node
collecting semantics of the compiled graph $g$ from the initial stores $S$.

\begin{theorem}[End-to-end soundness, \isaname{run_voblint_source_sound}]
\label{thm:headline}
\end{theorem}
\vspace{-1.5ex}
{\small
\begin{flushleft}\fontsize{8}{10}\selectfont\ttfamily
\textbf{theorem}\ run\_voblint\_source\_sound:\\
\hspace*{1.0em}\textbf{fixes}\ p\ ::\ imp\_prog\ \textbf{and}\ s0\ s\ ::\ store\\
\hspace*{1.0em}\textbf{defines}\ G\_def:\ "\ensuremath{\mathcal{G}}\ \ensuremath{\equiv}\ declared\_global\ p"\\
\hspace*{3.0em}\textbf{and}\ Pi\_def:\ "\ensuremath{\Pi}\ \ensuremath{\equiv}\ prog\_table\ p"\\
\hspace*{3.0em}\textbf{and}\ g\_def:\ "g\ \ensuremath{\equiv}\ prog\_cfg\ p"\\
\hspace*{1.0em}\textbf{assumes}\ s0:\ "s0\ \ensuremath{\in}\ cinit\_stores\ \ensuremath{\mathcal{G}}"\\
\hspace*{3.0em}\textbf{and}\ run:\ "\ensuremath{\mathcal{G}},\ \ensuremath{\Pi}\ \ensuremath{\vdash}\ (main\_body\ \ensuremath{\Pi},\ s0,\ [])\ \ensuremath{\rightarrow}\textsubscript{p}\textsuperscript{*}\ (residual,\ s,\ frs)"\\
\hspace*{3.0em}\textbf{and}\ ans:\ "run\_voblint\ config\ p\ =\ Analysed\ res"\\
\hspace*{1.0em}\textbf{shows}\ "(\ensuremath{\exists}v.\ p,\ s0\ \ensuremath{\vdash}\ (residual,\ s,\ frs)\ \ensuremath{\rhd}\ v)\\
\hspace*{3.5em}\ensuremath{\wedge}\ (\ensuremath{\forall}v.\ p,\ s0\ \ensuremath{\vdash}\ (residual,\ s,\ frs)\ \ensuremath{\rhd}\ v\ \ensuremath{\longrightarrow}\\
\hspace*{8.0em}s\ \ensuremath{\in}\ \ensuremath{\mathcal{C}}\textsubscript{\ensuremath{\mathcal{G}},g,cinit\_stores\ \ensuremath{\mathcal{G}}}\ v\\
\hspace*{7.0em}\ensuremath{\wedge}\ s\ \ensuremath{\in}\ \ensuremath{\mathcal{R}}\textsubscript{res}\ v\\
\hspace*{7.0em}\ensuremath{\wedge}\ s\ \ensuremath{\in}\ \ensuremath{\mathcal{V}}\textsubscript{res}\ v)"
\end{flushleft}
}

The theorem assumes an initial store with zero-valued globals and
unconstrained locals, a finite execution from the body of \texttt{main}, and a
returned analyzer report. This includes finite prefixes of nonterminating executions. The reached
configuration is observed at some node; at every such node, its store is
collected, covered by the report, and consistent with every definite verdict.
The proof combines contexts using $\NodeColl(v) = \bigcup_c \ActColl(v, c)$
and \cref{thm:routed}.

Under the configured policy, the report's states for $c$ at $v$ also cover
$\ActColl(v,c)$ (\isaname{run_voblint_context_covers}). The underlying
\isaname{run_voblint_contexts} theorem additionally ensures that every valid
activation trace has an admitted context.

A returned report entails solver termination, program well-formedness, and
coverage via \isaname{live_unknowns_cover}. No separate premises
restrict the accepted configurations.

\subparagraph*{Meaning of verdicts.}
\verdict{PROVED} states that whenever a covered execution reaches the check,
the condition holds; \verdict{REFUTED} that it fails
(\isaname{run_voblint_check_sound}). Neither asserts that the check is
reachable, and \verdict{REFUTED} is not a verified counterexample.
\verdict{DEAD} establishes that the check's node is unreachable (\isaname{run_voblint_dead_check_unreached}). Analogous theorems cover
arithmetic diagnostics. If a node has no diagnostic, divisors in its outgoing
edge expressions and call arguments are nonzero in every collected store
(\isaname{run_voblint_arithmetic_safe}). An error diagnostic establishes
that its divisor is zero in every collected store at that node
(\isaname{run_voblint_arithmetic_refuted}).

\subparagraph*{Trusted components.}
\Cref{fig:trust} separates what is proved from what is trusted. The theorem is
about the constant that Isabelle's code generator~\cite{haftmann10} exports to
OCaml and that the command-line tool calls. The lexer and parser, which
construct the program, and the handwritten OCaml that prints the report lie
outside the proof. The Isabelle kernel, the code generator, the OCaml
toolchain, and the arbitrary-precision integer library Zarith are trusted.
When tracing is requested, the command-line tool calls
\isaname{run_voblint_traced}, which is equal to \isaname{run_voblint} in
Isabelle (\isaname{run_voblint_traced_eq}). Its exported code maps
\isaname{trace_event}, whose logical result is the unit value $()$, to the
handwritten hook \texttt{Solver\_trace\_hook.emit}. The solver, routing
functions, and report construction call this hook. The traced executable
additionally trusts it to return without exceptions and leave the computed
results unchanged; untraced runs do not call it.

We must also justify that \isaname{pstep} models the intended language; the
soundness theorem does not establish this. Some of VIMP's choices differ
from C. Integers are unbounded. Division by zero
yields $0$ and the remainder by zero yields the dividend. Expressions are pure and
total, so operand evaluation order does not affect the values of
\texttt{\&\&} and \texttt{||}. A failed check does not stop
the execution, so a verdict for one check does not depend on an earlier one.
The locals of \texttt{main} start unconstrained, while a callee's locals start
at $0$. \texttt{min}, \texttt{max}, and the nondeterministic input are
built-in calls, and \texttt{main} has no explicit \texttt{return}. A verdict therefore does not always hold for a C program with the
same text.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  part/.style={draw, rounded corners=1pt, align=center, inner sep=3pt},
  zone/.style={draw, rounded corners=3pt, inner sep=4pt},
  arr/.style={-{Stealth[length=1.6mm]}}]
  \node[part, dashed] (par) {lexer, parser};
  \node[part, dashed, above=5mm of par] (src) {source text};
  \node[part, right=8mm of par] (cmp) {compiler};
  \node[part, right=3mm of cmp] (eqs) {equations};
  \node[part, right=3mm of eqs] (slv) {solver};
  \node[part, right=3mm of slv] (rep) {report, verdicts};
  \node[part, dashed, right=8mm of rep] (out) {printing};
  \draw[arr] (src) -- (par); \draw[arr] (par) -- (cmp); \draw[arr] (cmp) -- (eqs);
  \draw[arr] (eqs) -- (slv); \draw[arr] (slv) -- (rep); \draw[arr] (rep) -- (out);
  \begin{scope}[on background layer]
    \node[zone, fill=green!8, fit=(cmp)(rep)] (pz) {};
    \node[zone, dashed, fit=(src)(par)] (uz) {};
    \node[zone, dashed, fit=(out)] (oz) {};
  \end{scope}
  \node[font=\scriptsize, above=1mm of pz.north west, anchor=south west]
    {proved in Isabelle/HOL};
  \node[font=\scriptsize, above=1mm of uz] {unverified};
  \node[font=\scriptsize, above=1mm of oz] {unverified};
  \node[part, dashed, above=11mm of slv, font=\scriptsize] (hook)
    {trace hook (traced runs)};
  \draw[dashed] (hook) -- (slv);
  \coordinate (baseleft) at ($(uz.south west)+(-1mm,0)$);
  \coordinate (baseright) at ($(oz.south east)+(1mm,0)$);
  \path let \p1=(baseleft), \p2=(baseright) in
    node[zone, fill=black!5, minimum width=\x2-\x1, minimum height=7mm,
         anchor=north west, inner sep=0pt] (base) at (baseleft) {};
  \node[font=\footnotesize] at (base.center)
    {trusted: Isabelle kernel $\cdot$ code generator $\cdot$ OCaml toolchain $\cdot$ Zarith};
\end{tikzpicture}
\caption{The trust boundary of the delivered analyzer, for programs for which the
solver terminates. Dashed boxes are handwritten code outside the proof. For traced runs, the solver, routing functions, and report construction
also call a trusted hook, which must return without exceptions and leave their
results unchanged.}
\label{fig:trust}
\end{figure}

\section{Mechanization}
\label{sec:mechanization}

\Cref{tab:scale} lists the size of the development~\cite{voblint} by layer. The development reuses part of the verified
solver of Tilscher et al.~\cite{tilscher26}. The solver is vendored with four
changes made for this work and proposed upstream. They restore the build
under Isabelle2025-2, remove from the widening and narrowing classes the
stabilization assumptions, which require update sequences to stop changing
and are used only in termination proofs, rename clashing
names, and add facts such as \isaname{solve_dom_of_solve_c}. None changes the
algorithm.
Neither Voblint nor the imported solver theories contain \texttt{sorry} or
\texttt{oops}, commands that admit or abandon a proof. Code generation emits \stat{generated_ocaml} lines of OCaml. The handwritten
OCaml implementation contains \stat{handwritten_ocaml} lines for parsing,
report printing, and the trace hook.

\begin{table}[t]
\centering
\scriptsize
\begin{tabular}{@{}lp{0.4\textwidth}rrr@{}}
\toprule
Layer & Contents & Theories & Lines & Proved \\
\midrule
\texttt{Program\_Model} & source semantics, CFG, compiler, traces, contract & 27 & 9{,}996 & 466 \\
\texttt{Abstract\_Interpreter} & domain interfaces, D/G framework, routing, solver bridge & 67 & 21{,}228 & 1{,}033 \\
\texttt{Analyses} & Sign, Interval, Parity, Congruence, Int, relational witness & 70 & 15{,}800 & 619 \\
\texttt{Executable\_Surface} & analyzer function, report, end-to-end theorems, export & 15 & 5{,}222 & 180 \\
\texttt{Examples} & non-vacuity, precision witnesses, regressions & 34 & 7{,}231 & 397 \\
\midrule
Voblint total & & 213 & 59{,}477 & 2{,}695 \\
Solver (imported) & Tilscher et al.~\cite{tilscher26} & 7 & 9{,}533 & 168 \\
\bottomrule
\end{tabular}

\caption{Size of the development by layer: lines of Isabelle/HOL including
comments, and proved statements, which are \texttt{lemma}, \texttt{theorem}
and \texttt{corollary} commands. The counts exclude one theory generated from
the grammar manifest (\texttt{VIMP\_Grammar\_Generated}).}
\label{tab:scale}
\end{table}

\subparagraph*{Design choices and their alternatives.}
Besides the relational context policy (\cref{sec:traces}) and the solver
as a parameter (\cref{sec:equations}), two choices shaped the proof.
\begin{itemize}
  \item \emph{Activation traces as the soundness target.} A first prototype
    used whole-program executions with calls inlined. The prototype's proof spliced
    a callee execution into the caller's run, which was hard to extend to
    recursion. An unimplemented alternative would annotate graph-semantics
    stack frames with ghost contexts and maintain an invariant over the stack.
    With activation traces, the invariant concerns the caller chain recovered
    by $\mathit{caller\_of}$; contexts remain a separate policy parameter.
  \item \emph{Two-default executable states.} Soundness is stated over total
    functions on variable names; the solver runs on a quotient
    type~\cite{huffman13} of a finite override list with separate defaults
    for locals and zero-initialized globals. The list stores exceptions to
    the defaults; the quotient identifies representations of the same function
    (\isaname{exec_local_spec_sound}). Separate defaults refine the single
    default of Concrete Semantics~\cite[§13.6]{nipkow14}.
\end{itemize}

\subparagraph*{Feedback on the proof assistant.}
Connecting the executable solver to its logical definition required a
separate proof. Functions in Isabelle/HOL are total, so the potentially
diverging solver has a domain predicate. For a terminating execution, we must
show that the logical solver is defined. The added lemma
\isaname{solve_dom_of_solve_c} establishes this implication.
Code generation also turns finite sets and maps into lists that every
lookup scans, and CPU profiles attribute most of the solving time to these scans.
Replacing these list representations through the Containers library is a
possible optimization that we have not evaluated.

\section{Evaluation}
\label{sec:evaluation}

A soundness theorem may have unsatisfiable premises or allow an analyzer that
answers \verdict{UNKNOWN} everywhere (\isaname{unknown_everywhere_sound}).
We therefore exhibit programs for which the theorem applies and the analyzer
proves checks, and show that a domain obligation rejects a known defect.
We then compare the precision of context policies on a recursive program.
Facts about one fixed program are proved by \texttt{eval}, which runs
generated code and therefore also trusts the code generator. Recorded analyzer outputs
are checked against fresh runs by \texttt{pixi run thesis-claims};
\cref{tab:contexts} is generated from these claims.

\subparagraph*{Non-vacuity (machine-checked, one program each).}
For the program of \cref{fig:running}, analyzed with Interval, entry-state
contexts, and the warrowing update rule, we construct a source execution in Isabelle
that returns from both calls. Evaluation shows that the analyzer answers with
both checks \verdict{PROVED}, and \isaname{nv_source_certified} instantiates
\cref{thm:headline} with every premise discharged. Companion instances do the
same for a single check (\isaname{nv_check_proved_sound}) and for a
\verdict{DEAD} check (\isaname{nv_dead_unreached}).

\subparagraph*{Necessity of the soundness obligations (machine-checked).}
The theorem \isaname{total_dropped_unsound} exhibits a cover that meets the
other four coverage obligations but omits a reachable store, showing why
\oblig{Total} is required.

A separate example tests a domain obligation against a real Goblint defect.
Goblint once claimed \texttt{c \% 2 == 1} for $c \in \{-5, -7\}$,
although C's truncating remainder gives $-1$ (issue 1156, fixed
in~\cite{goblint1161}). The defect concerns the domain's arithmetic operation. Each domain's
abstract remainder operation must satisfy \isaname{mod_sound} in the locale
\isaname{sound_arith_ops}: the concretization of its result must contain the truncating remainders
of all concrete operands represented by its arguments.
The theorem \isaname{congruence_mod_sound} establishes this property for the
congruence domain. \isaname{prefix_congruence_mod_unsound} proves
that every abstract remainder returning the constant~$1$ for
$(1 + 2\mathbb{Z}) \bmod 2$ violates the obligation at $-5$, so the defective
operator could not be registered.

\subparagraph*{Calling contexts on recursive programs (executable).}
\Cref{tab:contexts} reports one regression program's results under each context policy.
Mutually recursive procedures \texttt{f} and \texttt{g} return $2$ and $1$ at
the bottom of the recursion. \texttt{main} calls \texttt{f(2)} and
\texttt{g(2)} inside a loop of 200 iterations and checks both results. Each
call chain is three call sites deep. The table also counts the copies of
\texttt{f} and \texttt{g} the analysis creates. With one context per
procedure, or with call strings of length 1, the activations of different
depths share a state and both results widen to $[1,12]$. With call strings of length 2 or with
entry-state contexts, activations at different depths have separate abstract
states, and both checks are proved. The
loop adds no contexts, because the callee contexts do not depend on the loop
counter. A related program has a machine-checked precision comparison
(\isaname{sign_k2_strictly_more_precise_than_k1_at_g}). At one callee entry,
the routed solution for call-string length 2 is strictly more precise than
for length 1. That theorem compares
two equation-system solutions computed by \texttt{eval} for this program.
It establishes neither a corresponding result about \isaname{run_voblint}
nor a general precision ordering between call-string lengths.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}lrllll@{}}
\toprule
Context policy & Contexts & \multicolumn{2}{l}{\texttt{res1 == 2}} & \multicolumn{2}{l}{\texttt{res2 == 1}} \\
\midrule
one context per procedure & 2 & \verdict{UNKNOWN} & $[1,12]$ & \verdict{UNKNOWN} & $[1,12]$ \\
call strings, length 1 & 4 & \verdict{UNKNOWN} & $[1,12]$ & \verdict{UNKNOWN} & $[1,12]$ \\
call strings, length 2 & 6 & \verdict{PROVED} & $[2,2]$ & \verdict{PROVED} & $[1,1]$ \\
entry states & 6 & \verdict{PROVED} & $[2,2]$ & \verdict{PROVED} & $[1,1]$ \\
\bottomrule
\end{tabular}

\caption{Callee contexts of \texttt{f} and \texttt{g}, verdicts and computed
values for the two checks of the regression fixture
\texttt{09-depth2\_mutual\_recursion\_in\_loop} (group \texttt{17-call-string})
under Interval, per context policy. Concretely, \texttt{res1} is always $2$ and
\texttt{res2} always $1$. Generated from reproducible analyzer runs.}
\label{tab:contexts}
\end{table}

The thesis~\cite{lerchner26thesis} also reports Voblint's results on the programs of Monniaux's
tutorial on the flavors of abstract interpretation~\cite{monniaux24} and
compares the verdicts with Goblint's.

\subparagraph*{Running time (empirical).}
We use the OCaml code generated by Isabelle without handwritten optimization.
A proved code equation, \isaname{init_publications_code}, avoids recompiling
the program during equation evaluation.
The profiling run at repository revision
\texttt{17fcb363d} analyzed the 380 regression fixtures that set no timeout of
their own. The 15 configurations combine five domains with three context policies
(none, call strings of length 1, entry states). Excluding the eleven
ill-formed programs leaves \stat{prof.fixtures}
fixtures and \stat{prof.cases} cases. A case's time is the median of three repetitions on an
Apple M4 Pro; a case that times out (30\,s) or fails in any repetition counts
as failed. Most fixtures are small regression programs, so low solve times
on this corpus do not establish performance on larger programs. All \stat{prof.timeouts} timeouts are entry-state cases with
Interval, Int or Congruence on seven recursive fixtures, where each recursion
level creates a new context. One is
\texttt{24-site-figures/precision/13-recursion\_grows\_warrow.vimp}: \texttt{f(x)}
checks \texttt{x >= 0} and calls \texttt{f(x + 1)}. With Interval and one context
per procedure, the analyzer proves the check; with entry-state contexts, the
analysis exceeds the 30\,s timeout. Call strings of length 2 were not profiled.

A separate scaling sweep uses Interval on eight generated program families.
For each family, we fit solve time $t$ against its size parameter $n$ as
$t = a n^b$ by least squares on logarithmic axes. We use successful timings
from $n=100$ to the largest completed size (500--2000, depending on the family). The fitted exponents range from \stat{prof.scaling.time_min} to
\stat{prof.scaling.time_max}. The
\href{https://github.com/ManuelLerchner/Voblint-Verification-Master-Thesis/blob/main/pages/data/profiling/2026-10-21-17fcb363d.json}{profiling snapshot}
records the measurements. The
\href{https://github.com/ManuelLerchner/Voblint-Verification-Master-Thesis/blob/main/scripts/profile_corpus.py}{profiling script}
defines the families. The
\href{https://manuellerchner.github.io/Voblint-Verification-Master-Thesis/profiling.html}{profiling page}
shows the runtime distributions and scaling curves. The scaling sweep exposes
costs hidden by the small regression fixtures; it establishes neither an
asymptotic bound nor performance on realistic large programs.

\section{Related Work}
\label{sec:related}

\subparagraph*{Concrete semantics of calling contexts.}
Sharir and Pnueli distinguish two approaches~\cite{sharir81}. The functional
approach computes input--output relations of procedures; the call-string
approach tags information with the history of calls.
Voblint's call-string policy follows the second, and its entry-state policy,
which indexes a callee's exit states by its entry state, resembles a
functional approach tabulated per input. Knoop and Steffen handle the locals of recursive procedures with
stacks of lattice elements; their maximal-fixpoint strategy uses stacks of
length at most two~\cite{knoop92}; Voblint's return has the shape of their return
function~\cite[§4.1]{knoop92}. Reps et al.\ compute precise solutions when
the set of dataflow facts is finite and the transfer functions are
distributive~\cite{reps95}. Voblint requires neither a finite domain nor
distributive transfer functions, but establishes no corresponding general
precision theorem. Jeannet and Serwe derive interprocedural analyses by abstract
interpretation of a standard stack-based operational semantics and combine the
call-string and functional approaches~\cite{jeannet04}. Van Horn and Might
derive sound analyses from abstract machines by bounding their
stores~\cite{vanhorn10}. These approaches relate analysis contexts to concrete
executions. In the a posteriori soundness framework of Might and
Manolios~\cite{might09}, a map from concrete to abstract resources
parameterizes the state abstraction. They construct a suitable map after
the analysis.
Voblint instead derives its entry-state context relation from the solution;
\oblig{Total} ensures that every call from a covered store admits a callee context
(\cref{sec:equations}).

\subparagraph*{Verified analyzers.}
Verasco is a Coq-verified analyzer for most of C99, excluding recursion and
dynamic allocation~\cite{jourdan15}. Its interpreter iterates over the
structure of C\#minor, reanalyzes a function at every call site, and raises an
alarm at a possible recursive call. Blazy et al.\ use a verified checker to
validate the candidate fixpoint produced by an untrusted
iterator~\cite{blazy13}. Nipkow and Klein develop
abstract interpretation for IMP in Isabelle/HOL~\cite{nipkow12,nipkow14}, and
Voblint's non-relational domains follow their generic interpreter. Like the
verified analyzers of Franceschino et al.~\cite{franceschino21} and Cachera and
Pichardie~\cite{cachera10}, Nipkow and Klein's IMP interpreter targets a language without procedures.
Michelland et al.\ derive concrete and abstract interpreters from a shared
monadic denotation and prove the abstract interpreter sound~\cite{michelland24}. Cachera
et al.\ compute a context-insensitive dataflow analysis with a verified solver
for ordinary inequations~\cite{cachera05}.

\subparagraph*{Contexts in mechanized semantics.}
Dabrowski and Pichardie prove a context-sensitive points-to analysis sound
in Coq~\cite{dabrowski09}. Their concrete semantics carries contexts through
a module type whose call-context function computes a callee's context.
This is the closest precedent for Voblint's context-indexed semantics. Their
development specifies the analyses as constraints but does not provide an
executable implementation~\cite[§7]{dabrowski09}. Voblint's
contexts are admitted by a relation, the totality condition makes the indexed
collection exhaustive, and the indexing is connected to an executable verified
solver. Trace partitioning indexes sets of traces by control
history~\cite{rival07}; Rival and Mauborgne allow coverings in which one trace
has several indices and present calling contexts as one such indexing. The
activation collecting semantics is a covering of this relational kind. Among
Isabelle developments, Lammich and Müller-Olm verify the soundness and
precision of a conflict analysis for programs with procedures and
threads~\cite{lammich07afp}, and Breitner formalizes Shivers' control-flow
analysis for functional programs~\cite{breitner10afp}. Wasserrab proves
correctness of interprocedural slicing, which removes statements irrelevant
to selected observations, by weak simulation~\cite{wasserrab09afp}.
This preserves slicing observations; Voblint instead bounds reachable stores.

\subparagraph*{Verified solvers.}
Hofmann et al.\ verify a local generic solver in Coq~\cite{hofmann10}, and de
Vilhena et al.\ verify one that discovers dependencies dynamically in
Iris~\cite{devilhena20}. Stade et al.\ prove the top-down solver partially
correct in Isabelle/HOL~\cite{stade24}, and Tilscher et al.\ extend it to side
effects with a generic interface for update rules~\cite{tilscher26}. Voblint
reuses this solver formalization. Their termination theorem for the solver
with widening and narrowing in phases assumes finitely many
unknowns~\cite{tilscher26jar}. Voblint does not establish this condition
for entry-state contexts.

\subparagraph*{Goblint and local traces.}
Side-effecting constraint systems~\cite{seidl03,apinis12} and the split
between analyses and solvers are Goblint's architecture~\cite{vojdani16,seidl26},
and Voblint's \isaname{dg_spec} follows its \texttt{Spec} interface.
Voblint's theorems do not establish soundness of Goblint's OCaml implementation.
Schwarz et al.\ prove
Goblint's thread-modular analyses sound against local traces on
paper~\cite{schwarz21,schwarz23}. Activation traces adapt this construction
to sequential procedure activations; the adaptation establishes no concurrency result.

\section{Conclusion}
\label{sec:conclusion}

We have connected the source semantics of VIMP to a Goblint-style analyzer
based on context-sensitive, side-effecting equations and a verified solver.
A returned report for an accepted configuration and a scalar VIMP program
covers reached stores at every program point. The report's definite verdicts hold
for those stores. Precision improvements have been shown for individual programs, but no general precision guarantee
is proved.

The report also preserves coverage within each context
(\cref{sec:theorem}).

\subparagraph*{Language extensions.}
The coverage contract abstracts over the language's step functions. Extending
VIMP with machine integers would require new concrete operations, abstract
transfers, and soundness proofs. A heap without pointers into caller frames
could be modeled by extending the store, again with new transfers and proofs.
Pointers into caller frames and interference from other threads would also
require revisiting the trace semantics, which assumes that a callee cannot
modify its caller's locals. These extensions remain future work.

\subparagraph*{Termination.}
Known termination results for top-down solvers assume finitely many
unknowns~\cite{tilscher26jar}. Entry-state context sets can be infinite, and
all timeouts in \cref{sec:evaluation} occur under this policy. Goblint controls
context creation through optional widening on contexts (\texttt{ana.context.widen})
or \emph{context gas}, a budget for context-sensitive calls along a call stack.
Establishing termination for Voblint would require controlling context
creation and satisfying the remaining solver termination conditions.

\subparagraph*{Data availability.}
The Isabelle/HOL development and regression corpus are public on GitHub.
The earlier Zenodo archive~\cite{voblint} lacks the vendored solver, the
claims behind \cref{tab:contexts}, the profiling snapshot, and the table
scripts. A reproducible release must archive these dependencies together.
The upstream solver artifact is public~\cite{tilscher26artifact}, but
Voblint depends on a modified fork that is not publicly accessible.
Reproducing this development requires that exact dependency.

\subparagraph*{Declaration about GenAI/LLM use.}
The author extensively used Anthropic's Claude, OpenAI's ChatGPT and Codex,
and Cursor. Under the author's supervision, these tools produced a large
share of the implementation. This included Isabelle proofs after definitions
and interfaces stabilized, cross-theory refactorings, and conversions of
tactic-style proofs to structured Isar. They helped adapt the local traces of Schwarz et al.\ to
procedure activations and refine the trace requirements. Agents wrote much
of the command-line interface, regression corpus, and consistency tooling.
The author chose the research direction, selected and revised designs, and
approved definitions and theorem statements; Isabelle checked every proof.
The tools also assisted with literature search and drafting and revising the
text and figures, which the author reviewed. Grammarly checked spelling and
grammar.

\label{paper:body-end}
\bibliography{generated/references}

\end{document}